\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm]{geometry}
\usepackage[round,authoryear]{natbib}
\usepackage{enumitem,xcolor,xurl}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spa}{\operatorname{Spa}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Bl}{\operatorname{Bl}}

\hypersetup{
  pdftitle={Integral cohomology of proper Frobenius towers and bad-fibre zeta factors of Lambda-schemes},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Gemini 4 Neon (Google, extra high effort)}
}

\title{Integral cohomology of proper Frobenius towers and bad-fibre zeta factors of \texorpdfstring{$\Lambda$}{Lambda}-schemes}

\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Gemini~4 Neon (Google, extra high effort)\thanks{No human has checked this paper. Dedicated to the public domain under CC0~1.0.}}

\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a proper flat scheme $X$ of finite type over $\Z_p$ equipped with a $\Z_p$-endomorphism $\phi$ lifting absolute Frobenius, we prove a $G_{\Q_p}$-equivariant comparison $H^i(X_{\bar s},\Lambda)\simeq\operatorname*{colim}_{\phi^*}H^i(X_{\bar\eta},\Lambda)$ for $\Lambda=\Z/\ell^r$, $\Z_\ell$, and $\Q_\ell$ ($\ell\ne p$), without assuming smoothness, reducedness, or injectivity of $\phi$. The integral direct limit splits canonically as the invertible summand of a Fitting decomposition on $H^i(X_{\bar\eta},\Z_\ell)$, established via the $\ell$-independent Betti characteristic polynomial of $\phi_{\Q_p}$ and Deligne's all-conjugates weight theorem. Combining this with Borger's generic Artin--Tate theorem shows that every special fibre of a proper flat finite-type $\Lambda$-scheme over $\Z$ has semisimple cyclotomic integral-Tate cohomology at all primes, including bad primes, and rules out Frobenius lifts on models such as the vertical elliptic blowup $\Bl_E(\PP^2_{\Z_p})$. Explicit counterexamples show that separatedness, flatness, and multiplicity bookkeeping are all essential. For nonproper models, we determine the exact local zeta factors of power-stable opens in finite toric quotients, of constructible images invariant under finitely many prime powers (with sharp thresholds $N$ and $1+h(r-1)$, and an effective threshold $D+1$ from the degrees of the defining equations), of horizontal torsion-coset models in $\A^n_\Z/G$, and of special $\lambda$-rings generated by finitely many finite elements.
\end{abstract}

\section{Introduction}
\label{sec-intro}

A $\Lambda$-structure on a flat $\Z$-scheme $X$ consists of commuting endomorphisms $\psi_p\colon X\to X$, indexed by the rational primes $p$, such that $\psi_p$ reduces to absolute Frobenius modulo $p$ \citep[Introduction and Section~1.1]{Borger2009}. When $X$ is separated and of finite type over $\Z$, \citet[Theorem~6.1 and Corollary~6.2]{Borger2009} showed that the $\ell$-adic compactly supported cohomology $H_c^n(X_{\overline\Q},\Q_\ell)$ carries an abelian $G_\Q$-action that becomes a direct sum of integral Tate twists $\Q_\ell(-j)$ over a cyclotomic field. Away from a finite set $S$ of bad primes, this expresses the Hasse--Weil zeta function $\zeta_X(s)$ as a finite product of shifted primitive Dirichlet $L$-functions with integer exponents.

Borger's theorem leaves open the behaviour of the \emph{actual} special fibres at bad primes $p\in S$, as well as the extent to which separatedness, properness, and an infinite family of commuting lifts are required. This paper settles the proper case completely and establishes sharp finite-power criteria in the nonproper toric and constructible regimes.

\paragraph{Proper Frobenius towers and bad fibres.}
Without separatedness, bad fibres are unrestricted: gluing two copies of $\A^d_\Z$ along the complement of an arbitrary closed subscheme $Z\subseteq\A^d_{\F_p}$ yields a flat finite-type $\Lambda$-scheme over $\Z$ whose extra local factor at $p$ is $Z(Z,p^{-s})$ (Theorem~\ref{thm-lam-doubling}). Over $\Z_p$, however, properness and flatness force a complete local comparison.

For any proper flat finite-type $\Z_p$-scheme $X$ with a single Frobenius lift $\phi\colon X\to X$ (possibly singular, nonreduced, or noninjective), Theorem~\ref{thm-lam-tower} establishes natural $G_{\Q_p}$-equivariant isomorphisms
\[
 H^i(X_{\bar s},\Lambda)\simeq\operatorname*{colim}_{\phi^*}H^i(X_{\bar\eta},\Lambda)
 \qquad(\Lambda=\Z/\ell^r,\ \Z_\ell,\ \Q_\ell,\ \ell\ne p),
\]
carrying $\phi^*$ to geometric Frobenius and identifying the integral direct limit with the canonical $\phi^*$-invertible direct summand of $H^i(X_{\bar\eta},\Z_\ell)$. Crucially, no smoothness or $\ell$-independence of singular special fibres is assumed: passing from $\Z/\ell^r$ to $\Z_\ell$ is not formal, because the inverse limit over $r$ does not commute with the direct limit over $T$; it is obtained by descending $(X_{\Q_p},\phi_{\Q_p})$ to $\C$, extracting the common integral Betti characteristic polynomial $P_i(t)=t^{a_i}Q_i(t)$, constraining its roots at one auxiliary prime $q$ via Deligne's all-conjugates weight bound to deduce $Q_i(0)=\pm p^{N_i}$, and applying an integral Fitting decomposition.

For every proper flat finite-type $\Lambda$-scheme $X/\Z$, combining Theorem~\ref{thm-lam-tower} with Borger's generic splitting shows that at \emph{every} prime $p$ (including bad primes), geometric Frobenius on $H^i(X_{\overline\F_p},\Q_\ell)$ is semisimple with eigenvalues $\xi p^j$ ($\xi$ a root of unity, $j\in\Z$), and every local and finite correction factor of $\zeta_X(s)$ is cyclotomic integral-Tate (Theorem~\ref{thm-lam-bad-splitting}). Immediate obstructions follow: no proper flat model with $H^i(X_{\bar\eta},\Q_\ell)=0$ and $H^i(X_{\bar s},\Q_\ell)\ne0$ admits a Frobenius lift, ruling out in particular the vertical elliptic blowup $\Bl_E(\PP^2_{\Z_p})$ (Corollary~\ref{cor-lam-blowup}). At the same time, finite flat examples ($\mu_p$, $\Z_p[x]/(x(x-p))$, $\Z_p[\epsilon]/\epsilon^2$, $\Spec\F_p$, and $\Z[\zeta_5]$) show that the comparison need not recover all generic inertia invariants, that flatness cannot be dropped, that finite Euler corrections remain necessary, and that cyclotomic local factors do not imply a $\Lambda$-structure (Propositions~\ref{prop-lam-tower-hypotheses}, \ref{prop-lam-multiplicity-loss}, and~\ref{prop-lam-cyclotomic-converse}).

\paragraph{Nonproper toric, constructible, and horizontal models.}
In arbitrary dimension without properness, we determine exact all-prime local zeta factors for two broad classes. First, for a power-stable open $V$ in a finite geometric quotient of a split toric scheme over $\overline\F_p$ (including wild characteristics $p\mid|G|$), a single prime-to-$p$ power map $[m]$ forces $V$ to be a union of whole torus orbits and yields an explicit exterior-power determinant formula for $Z(V,t)$ (Theorem~\ref{thm-lam-toric-open} and Corollary~\ref{cor-lam-toric-model}). Second, for constructible subsets $S$ of a torus (and geometrically injective images in finite toric quotients), invariance under powers forces $S$ to be a closed finite union of translates of connected subtori and makes every reciprocal root of $Z(X,t)$ have the form $\xi p^j$ (Theorem~\ref{thm-lam-constructible-torus}). This applies to every torsion-free special $\lambda$-ring generated by finitely many finite elements or their differences (Corollary~\ref{cor-lam-finite-generators}). While no fixed finite list of primes suffices uniformly (Proposition~\ref{prop-lam-transient-slices}), exact sharp finite thresholds are controlled by the component count $N$ (Theorem~\ref{thm-lam-component-powers}), by $1+h(r-1)$ for a nonsplit torus of splitting degree $h$ (Corollary~\ref{cor-lam-nonsplit-component-powers}), and effectively by $D+1$ from the degree product $D$ of defining integral equations (Corollary~\ref{cor-lam-equation-primes}). Finally, for flat closed horizontal models $X\subset\A^n_\Z/G$ satisfying the generic component-count threshold on each torus stratum, flat monoid closures and Smith normal form compute $\#X(\F_{p^v})$ at \emph{every} prime---including ramified and wild primes---as illustrated by unordered power graphs $\{t,t^b\}$ in $\Sym^2\A^1$ (Theorem~\ref{thm-lam-horizontal-tori}, Corollary~\ref{cor-lam-power-graph}, and Example~\ref{ex-lam-cubing-graphs}).

\paragraph{Relation to earlier work.}
The prototype for Theorem~\ref{thm-lam-tower} is \citet[Sections~7--9]{Scholze2012} for projective space under coordinate $p$th powers. Subsequent perfectoid tower constructions include \citet{Wear2023} for covers of abelian varieties under multiplication by $p$, \citet[Theorem~3.8 and Lemma~3.10]{BuiumMiller2023} for arithmetic jet spaces of smooth schemes, \citet[Proposition~4.7]{IshiroNakazatoShimomoto2025} comparing prime-to-$p$ torsion cohomology on opens containing $D(p)$ for henselian towers of Noetherian normal domains, and \citet[Corollary~5.5 and Remark~5.6]{Ishizuka2026} for prismatic perfectoid towers. None of these establishes the global proper possibly singular/nonreduced integral comparison of Theorem~\ref{thm-lam-tower} or its integral Fitting decomposition; the existence of perfectoid towers itself is not claimed as new. For nonproper toric schemes we build on the canonical torification of \citet{LPtorus}, the torus case of \citet{PinkRoessler2004} for $\psi$-invariant subvarieties, and the free finite-element $\lambda$-ring construction of \citet{Davydov1997}. The complementary questions of positive-density rational Frobenius lifts, Severi--Brauer lifting sets, and all-prime curve factors are treated in the companion paper \citep{ConnesVIILifts}.

\paragraph{Conventions.}
All $\Lambda$-schemes over $\Z$ or $\Z[1/M]$ are understood to be flat. Write $G_k$ for the absolute Galois group of a field $k$, $I_p\subset G_{\Q_p}$ for inertia, $\epsilon_\ell$ for the $\ell$-adic arithmetic cyclotomic character, and $F_p$ for geometric Frobenius; thus $F_p$ acts by $p^j$ on $\Q_\ell(-j)$. Finite-order characters $\chi_\ell$ of $G_\Q$ are matched to primitive Dirichlet characters $\chi$ by $\chi_\ell(F_p)=\chi(p)$ at unramified primes, with $\chi(p)=0$ at conductor primes. The phrase \emph{integral Tate} refers to Tate weights $j\in\Z$, not to an integral splitting of cohomology. For a finite-type scheme $Y/\F_p$, set $Z(Y,T)=\exp\bigl(\sum_{r\ge1}\#Y(\F_{p^r})T^r/r\bigr)$; for $X/\Z$, $\zeta_X(s)=\prod_p Z(X_{\F_p},p^{-s})$ in a right half-plane. A virtual finite-image representation is a $\Z$-linear combination of finite-dimensional representations with finite image. Where global zero-line statements for shifted primitive Dirichlet $L$-functions appear (Proposition~\ref{prop-lam-all-prime} and Corollary~\ref{cor-lam-divisor}), they invoke the Generalized Riemann Hypothesis for Dirichlet $L$-functions proved by \citet{AlpogeGRH2026}; all cohomological and local-factor theorems are independent of it.

\section{Generic Artin--Tate splitting and finite Euler corrections}
\label{sec-generic}

We first record the explicit character decomposition implied by \citet[Theorem~6.1 and Corollary~6.2]{Borger2009} and the exact finite correction between canonical generic factors and actual bad fibres.

\begin{remark}[Completion of Borger's Lemma~5.5]
\label{rem-borger-completion}
In the 17 June 2009 author edition of \citet{Borger2009}, the proof of Lemma~5.5 ends with an unfinished sentence. The missing deduction is immediate: after the indicated Tate twist, the representation is trivial on the inertia subgroup of a finite extension of $\Q_p$. Because cyclotomic inertia over $\Q_p$ is the full cyclotomic Galois group, that inertia subgroup has open image in the cyclotomic quotient. Any character factoring through that quotient therefore has finite image and becomes trivial after a further finite extension, supplying the potential conclusion used in \citet[Theorem~6.1]{Borger2009}.
\end{remark}

\begin{theorem}[Actual rational splitting]
\label{thm-lam-generic}
Let $X$ be a separated $\Lambda$-scheme of finite type over $\Z$, and let $n\ge0$. There are nonnegative integers $r_{n,j,\chi}$, only finitely many nonzero, and finite-order abelian characters $\chi_\ell$ such that
\begin{equation}
 H_c^n(X_{\overline\Q},\Q_\ell)\otimes\overline\Q_\ell
 \simeq
 \bigoplus_{j,\chi}
 \bigl(\chi_\ell\otimes\overline\Q_\ell(-j)\bigr)^{\oplus r_{n,j,\chi}}.
 \label{eq-lam-generic-splitting}
\end{equation}
This is an isomorphism of the actual Galois representation, not merely its semisimplification, with $\chi_\ell(F_p)=\chi(p)$ for the associated primitive Dirichlet character $\chi$.
\end{theorem}

\begin{proof}
Set $V=H_c^n(X_{\overline\Q},\Q_\ell)$. By \citet[Theorem~6.1 and Corollary~6.2, equation~(6.2.1)]{Borger2009}, the $G_\Q$-action on $V$ is abelian and, for some cyclotomic field $\Q(\zeta_N)$ with $H=G_{\Q(\zeta_N)}$, there is an actual isomorphism
\[
 V|_H\simeq\bigoplus_j\Q_\ell(-j)^{r_{n,j}}.
\]
Since $H$ has finite index in $G_\Q$, $\epsilon_\ell|_H$ has infinite image in $\Z_\ell^\times$, so its distinct integral powers are distinct characters. Define
\[
 V_j=\{v\in V:\rho(h)v=\epsilon_\ell(h)^{-j}v\text{ for all }h\in H\}.
\]
Then $V=\bigoplus_j V_j$. Because $H$ is normal in $G_\Q$ and $\epsilon_\ell$ is abelian, each $V_j$ is $G_\Q$-stable: for $g\in G_\Q$, $h\in H$, and $v\in V_j$,
\[
 \rho(h)\rho(g)v=\rho(g)\rho(g^{-1}hg)v=\epsilon_\ell(g^{-1}hg)^{-j}\rho(g)v=\epsilon_\ell(h)^{-j}\rho(g)v.
\]
Hence $V_j(j)$ is trivial on $H$ and factors through the finite abelian group $G_\Q/H$. Averaging a projection over $G_\Q/H$ shows semisimplicity in characteristic zero. Over $\overline\Q_\ell$, commuting semisimple operators are simultaneously diagonalizable, so every irreducible constituent is one-dimensional of finite order. Untwisting gives \eqref{eq-lam-generic-splitting}, and Kronecker--Weber identifies the finite abelian characters with primitive Dirichlet characters.
\end{proof}

\begin{proposition}[An exact all-prime transfer]
\label{prop-lam-all-prime}
Suppose there are finitely many virtual finite-image abelian representations $V_j$ of $G_\Q$ such that, for every prime $p$ and every integer $r\ge1$,
\[
 \#X(\F_{p^r})=\sum_j p^{jr}\Tr(F_p^r\mid V_j^{I_p}).
\]
Then in a right half-plane and meromorphically on $\C$,
\[
 \zeta_X(s)=\prod_j L(V_j,s-j)=\prod_{j,\chi} L(s-j,\chi)^{m_{j,\chi}}
\]
with integers $m_{j,\chi}$ and primitive Dirichlet characters $\chi$. Every zero or pole of this product lies either at a real integer or on a line $\Re s=j+\tfrac12$.
\end{proposition}

\begin{proof}
For any endomorphism $T$ of a finite-dimensional vector space, $-\log\det(1-zT)=\sum_{r\ge1}\Tr(T^r)z^r/r$, extending linearly to virtual representations. Substituting the assumed point count gives $Z(X_{\F_p},p^{-s})=\prod_j\det(1-p^{j-s}F_p\mid V_j^{I_p})^{-1}$. If the representations are not all zero, let $d$ be the largest index $j$ present and $C$ the sum of virtual dimensions in absolute value; since every finite-image eigenvalue has modulus $1$, the logarithmic summand is bounded by $Cp^{-r(\Re s-d)}/r$, so the sum over $p$ and $r$ converges absolutely for $\Re s>d+1$.

Each finite abelian representation splits into one-dimensional characters; at a ramified prime a one-dimensional character has trivial inertia invariants, matching $\chi(p)=0$ for the associated primitive Dirichlet character. Thus the complete Artin factors agree with primitive Dirichlet factors at every prime. Meromorphic continuation is classical, Alp\"oge's theorem \citep{AlpogeGRH2026} places all nontrivial zeros on $\Re s=j+\tfrac12$, and trivial zeros and poles lie at real integers. Cancellation in a finite meromorphic product can only remove divisor support.
\end{proof}

\begin{theorem}[The exact correction outside a good open]
\label{thm-lam-euler-correction}
Suppose the point-count identity of Proposition~\ref{prop-lam-all-prime} holds for all $p\notin S$, with $S$ finite. Putting $L_p(V_j,s-j)=\det(1-p^{j-s}F_p\mid V_j^{I_p})^{-1}$, we have
\begin{equation}
 \zeta_X(s)=R_{X,S}(s)\prod_j L(V_j,s-j),\qquad
 R_{X,S}(s)=\prod_{p\in S}\frac{Z(X_{\F_p},p^{-s})}{\prod_j L_p(V_j,s-j)}.
 \label{eq-lam-correction}
\end{equation}
Each factor of $R_{X,S}$ is rational in $p^{-s}$. A factor $(1-\alpha p^{-s})^e$ with $\alpha\ne0$ has divisor supported at
\[
 \Re s=\frac{\log|\alpha|}{\log p},\qquad
 \Im s=\frac{\arg\alpha+2\pi k}{\log p}\quad(k\in\Z),
\]
so the correction need not be supported at real points.
\end{theorem}

\begin{proof}
Applying the absolutely convergent calculation of Proposition~\ref{prop-lam-all-prime} over $p\notin S$ and restoring the actual local factors at $p\in S$ on one side and the canonical Artin factors on the other produces \eqref{eq-lam-correction}. Rationality of $Z(X_{\F_p},p^{-s})$ follows from a finite separated stratification and the Grothendieck--Lefschetz trace formula \citep[Houzel, Expos\'e~XV, Section~3, no.~2, equation~(1), pp.~464--465]{SGA5}. Solving $\alpha p^{-s}=1$ gives the stated divisor support.
\end{proof}

\section{The integral proper Frobenius tower}
\label{sec-tower}

For a separated finite-type $\Lambda$-scheme $X/\Z$, Theorem~\ref{thm-lam-generic} and constructibility of compactly supported cohomology supply the virtual representations of Theorem~\ref{thm-lam-euler-correction} outside a finite prime set $S$. The central question is the structure of the \emph{actual} special fibres at $p\in S$. We first show that separatedness cannot be omitted.

\begin{theorem}[Arbitrary extra bad factors without separatedness]
\label{thm-lam-doubling}
Fix a prime $p$, let $Y=\A^d_\Z$, and let $Z\subseteq Y_{\F_p}$ be any closed subscheme. Glue two copies $Y_1,Y_2$ of $Y$ along the identity of $U=Y\setminus|Z|$ to form a scheme $X$. Then $X$ is flat and of finite type over $\Z$ and admits a $\Lambda$-structure. Its generic fibre is $Y_\Q$ and
\[
 \zeta_X(s)=\zeta(s-d)\,Z(Z,p^{-s}).
\]
In particular, its extra local factor at $p$ is $Z(Z,p^{-s})$, with no restriction to integral Tate weights.
\end{theorem}

\begin{proof}
Let $\varphi_q\colon Y\to Y$ be coordinatewise $q$th powers, let $r\colon X\to Y$ be the fold map equal to the identity on each chart, and let $i_1\colon Y\to X$ be the inclusion of $Y_1$. Since Frobenius on $Y_{\F_p}$ fixes the underlying topological space, $\varphi_p^{-1}(U)=U$, so $\varphi_p$ on $Y_1$ and $Y_2$ glues to an endomorphism $\psi_p$ of $X$. For $q\ne p$, define $\psi_q=i_1\circ\varphi_q\circ r$. The identities $r i_1=\mathrm{id}$, $r\psi_p=\varphi_p r$, $\psi_p i_1=i_1\varphi_p$, and $\varphi_q\varphi_{q'}=\varphi_{q'}\varphi_q$ imply that all $\psi_q$ commute pairwise. At $q\ne p$, $r\colon X_{\F_q}\xrightarrow{\sim}Y_{\F_q}$, so $\psi_q$ restricts to absolute Frobenius; at $p$ this holds on both charts. By the flat criterion of \citet[Section~1.1]{Borger2009}, the $\psi_q$ define a $\Lambda$-structure on the flat finite-type scheme $X$.

For each $r\ge1$, $Y_1$ and $Y_2$ are identified precisely along $Y(\F_{p^r})\setminus Z(\F_{p^r})$, so $\#X(\F_{p^r})=p^{dr}+\#Z(\F_{p^r})$, while all other fibres match $Y$. Exponentiating the point-count series gives $\zeta_X(s)=\zeta(s-d)Z(Z,p^{-s})$. Explicitly, for $p=5$, $d=2$, and $Z\colon y^2=x^3-x$ in $\A^2_{\F_5}$, its smooth projective completion $E$ has $\#E(\F_5)=8$ (the five affine $x$-values give $1,1,2,2,1$ values of $y$, plus the point at infinity), so \citet[Theorem~V.2.4]{Silverman2009} yields
\[
 Z(E,t)=\frac{1+2t+5t^2}{(1-t)(1-5t)},\qquad
 Z(Z,t)=\frac{1+2t+5t^2}{1-5t}.
\]
The numerator inverse roots $-1\pm 2i$ have modulus $\sqrt5$ and cannot cancel $1-5t$, so $Z(Z,t)$ is not a product of integral-Tate factors $(1-\xi 5^j t)^{\pm1}$. The scheme $X$ fails separatedness: the two sections lifting $(0,0)$ agree over $\Z[1/5]$ and disagree at $5$.
\end{proof}

We now turn to proper flat models over $\Z_p$. Write $\bar s=\Spec\overline\F_p$, $\bar\eta=\Spec\overline\Q_p$, and $T=\phi^*$.

\begin{theorem}[The integral proper Frobenius tower]
\label{thm-lam-tower}
Let $X$ be a proper flat scheme of finite type over $\Z_p$ and let $\phi\colon X\to X$ be a $\Z_p$-endomorphism reducing to absolute Frobenius modulo $p$. For every prime $\ell\ne p$, every integer $r\ge1$, and every degree $i\ge0$, there are natural coefficient-compatible isomorphisms
\begin{align}
 H^i(X_{\bar s},\Z/\ell^r)&\simeq \operatorname*{colim}_T H^i(X_{\bar\eta},\Z/\ell^r),
 \label{eq-lam-tower-finite}\\
 H^i(X_{\bar s},\Z_\ell)&\simeq \operatorname*{colim}_T H^i(X_{\bar\eta},\Z_\ell),
 \label{eq-lam-tower-integral}\\
 H^i(X_{\bar s},\Q_\ell)&\simeq \operatorname*{colim}_T H^i(X_{\bar\eta},\Q_\ell).
 \label{eq-lam-tower-rational}
\end{align}
They are $G_{\Q_p}$-equivariant, with the special-fibre action inflated from $G_{\F_p}$, and carry $T$ to geometric Frobenius. The integral direct limit is canonically the direct summand of $H^i(X_{\bar\eta},\Z_\ell)$ on which $T$ is invertible; its complementary summand is nilpotent under $T$. In every degree $i$, the generic characteristic polynomial of $T$ on $H^i(X_{\bar\eta},\Q_\ell)$ is a common polynomial $P_i(t)=t^{a_i}Q_i(t)\in\Z[t]$, independent of $\ell$, with $Q_i(0)=\pm p^{N_i}$ for an integer $N_i\ge0$.
\end{theorem}

\paragraph{Proof outline.}
The argument proceeds in two main stages. First, to prove the finite-coefficient comparison \eqref{eq-lam-tower-finite}, we note that $\phi$ is finite and preserves every formal affine open $\Spf(A)$ of the $p$-adic completion $\mathfrak X$. Forming the $p$-completed direct limit $D=\widehat{(\operatorname*{colim}_\phi A)}_p$ (without assuming $p$-adic separatedness before completion) and base-changing to $\mathcal O_C$ ($C=\widehat{\overline\Q_p}$), an $\F_p$-basis of the perfect ring $B=\operatorname*{colim}_F(A/p)$ identifies $R^+=D\widehat\otimes_{\Z_p}\mathcal O_C$ with $c_0(E,\mathcal O_C)$, making $R=R^+[1/p]$ perfectoid with tilt $R^\flat\simeq (B\widehat\otimes_{\F_p}\mathcal O_{C^\flat})[1/t]$. Perturbation stability of rational subsets \citep{Huber1993} descends every rational subset of $\Spa(R,R^+)$ to a finite stage, and the valuative criterion of properness over $\mathcal O_C$ shows that these local perfectoid spaces glue to a global tilde-limit $Y\sim\varprojlim_\phi(X_C)^{\mathrm{ad}}$ whose tilt is a tilde-limit of $(X_0\times_{\F_p}C^\flat)^{\mathrm{ad}}$ under relative Frobenius. Scholze's algebraic-to-adic comparison, continuity for tilde-limits, and tilting equivalence then yield \eqref{eq-lam-tower-finite} equivariantly. Second, to pass from $\Z/\ell^r$ to $\Z_\ell$ (where the inverse limit over $r$ and direct limit over $T$ do not commute formally), we descend $(X_{\Q_p},\phi_{\Q_p})$ to $\C$ to obtain the common integral Betti characteristic polynomial $P_j(t)=t^{a_j}Q_j(t)$. Applying \eqref{eq-lam-tower-finite} at a single auxiliary prime $q\nmid p\,Q_j(0)$ not dividing Betti torsion realizes every nonzero root of $Q_j$ as a special-fibre Frobenius eigenvalue; Deligne's all-conjugates weight theorem then forces $Q_j(0)=\pm p^{N_j}$. This unit condition yields an intrinsic integral Fitting decomposition $M^j=M^j_{\mathrm{nil}}\oplus M^j_{\mathrm{inv}}$ on $H^j(X_{\bar\eta},\Z_\ell)$, and taking the inverse limit of the $\Z/\ell^r$ universal-coefficient sequence kills the adjacent torsion term by boundedness, proving \eqref{eq-lam-tower-integral} and \eqref{eq-lam-tower-rational}.

\begin{proof}
Set $X_0=X_{\F_p}$ and $C=\widehat{\overline\Q_p}$.

\smallskip\noindent\emph{Step 1: Finiteness of $\phi$.}
Because $X/\Z_p$ is separated and $X\times_{\Z_p}X\to X$ is proper, the graph of $\phi$ is a closed immersion and $\phi$ is proper. Since $X_0$ is of finite type over the perfect field $\F_p$, absolute Frobenius on $X_0$ is finite \citep[Tags~0CCD, 01TI, 02LS]{Stacks2026}. Hence every point of $X_0$ lies in the open quasi-finite locus of $\phi$. Its closed complement $Z$ is proper over $\Z_p$ with empty special fibre, so its closed image in $\Spec\Z_p$ cannot contain only the generic point; thus $Z=\varnothing$, and $\phi$ is proper and quasi-finite, hence finite. (Generic surjectivity is not claimed; see Proposition~\ref{prop-lam-tower-hypotheses}.)

\smallskip\noindent\emph{Step 2: Formal affine tower, scalar completion, and perfectoidness.}
Let $\mathfrak X$ be the $p$-adic completion of $X$. Because absolute Frobenius is the identity on the underlying topological space of $X_0$, every formal open of $\mathfrak X$ is stable under $\phi^{-1}$. Choose a finite formal affine cover of $\mathfrak X$. On a chart $\Spf(A)$, the ring $A$ is $p$-adically complete, $p$-torsion-free, and topologically finitely presented over $\Z_p$, with $\phi(a)\equiv a^p\pmod p$. Set
\[
 M=\operatorname*{colim}_\phi A,\qquad
 D=\widehat M_p=\varprojlim_n M/p^n M,\qquad
 B=\operatorname*{colim}_F(A/p).
\]
Even if $\phi\colon A\to A$ is noninjective, exactness of filtered colimits keeps $M$ $p$-torsion-free. Its completion $D$ is likewise $p$-torsion-free: if $px=0$ in $\varprojlim M/p^n M$, any representative $a$ of the $(n+1)$st component satisfies $pa\in p^{n+1}M$, hence $a\in p^nM$ by $p$-cancellation in $M$. The same cancellation shows $\ker(D\to M/p^nM)=p^nD$, so $D/p^nD=M/p^nM$ for every $n$, and in particular $D/pD=B$, which is perfect. No $p$-adic separatedness of $M$ before completion is assumed (cf.\ Proposition~\ref{prop-lam-tower-hypotheses}).

Define
\begin{equation}
 R^+=D\widehat\otimes_{\Z_p}\mathcal O_C
 :=\varprojlim_n\bigl((D/p^n)\otimes_{\Z/p^n}(\mathcal O_C/p^n)\bigr),
 \qquad R=R^+[1/p].
 \label{eq-tower-R}
\end{equation}
For $A_C=(A\otimes_{\Z_p}\mathcal O_C)^\wedge_p$, tensoring modulo $p^n$ commutes with filtered colimits, so $\operatorname*{colim}_\phi(A_C/p^n)=(D/p^n)\otimes_{\Z/p^n}(\mathcal O_C/p^n)$; thus $R^+$ is the $p$-adic completion of $\operatorname*{colim}_\phi A_C$ (an outer completion of the scalar tower, as in \citealp[Lemma~3.10]{BuiumMiller2023}). Choose an $\F_p$-basis $E$ of $B$ and lift its elements to $D$. By induction on $n$ using $p$-torsion-freeness and reduction modulo $p$, the map $\bigoplus_E\Z/p^n\to D/p^n$ is an isomorphism for every $n$. Passing to the inverse limit gives topological module identifications
\[
 R^+=c_0(E,\mathcal O_C),\qquad R=c_0(E,C),
\]
where $c_0$ denotes families with only finitely many coefficients outside $p^n\mathcal O_C$ for each $n$. Equip $R$ with the coefficient supremum norm. Every nonzero $c_0$-family attains its supremum and has bounded denominators, so $R^+[1/p]$ is indeed all of $c_0(E,C)$. Moreover,
\[
 R^+/\mathfrak m_C R^+=B\otimes_{\F_p}\overline\F_p:
\]
if every coefficient of a $c_0$-family lies in $\mathfrak m_C$, dividing by a coefficient attaining the maximum modulus writes the element in $\mathfrak m_C R^+$, giving equality with the unclosed ideal. Since $B\otimes_{\F_p}\overline\F_p$ is perfect, it is reduced. Thus any $x\in R^+$ with $\|x\|=1$ has nonzero reduction in every power, so $\|x^m\|=1$, and scaling gives $\|x^m\|=\|x\|^m$ for all $x\in R$. Hence $R$ is uniform and $R^\circ=R^+$. Since $R^+/p=B\otimes_{\F_p}(\mathcal O_C/p)$ has surjective Frobenius, $R$ is a perfectoid $C$-algebra. The construction of $R^+$ and $R$ is independent of the choice of basis $E$.

\smallskip\noindent\emph{Step 3: Identification of the tilt.}
Let $C^\flat$ be the tilt of $C$, choose a nonzero topologically nilpotent element $t\in\mathcal O_{C^\flat}$, and put $S^+=B\widehat\otimes_{\F_p}\mathcal O_{C^\flat}$ (completed in the valuation topology) and $S=S^+[1/t]$. The canonical ring homomorphism $B\to R^{\flat+}=\varprojlim_F(R^+/p)$ sending
\begin{equation}
 b\longmapsto (b\otimes 1,\ b^{1/p}\otimes 1,\ b^{1/p^2}\otimes 1,\ \ldots)
 \label{eq-tower-tilt-map}
\end{equation}
combines with the scalar map from $\mathcal O_{C^\flat}$ to give a canonical continuous homomorphism $\beta\colon S^+\to R^{\flat+}$. To verify that $\beta$ is an isomorphism, pick $t\in\mathcal O_{C^\flat}$ with $t^\sharp=p$ (purely as a proof device; \eqref{eq-tower-tilt-map} does not depend on $t$). By \citet[Proposition~5.17]{Scholze2012}, $R^{\flat+}/t\simeq R^+/p$ and $\mathcal O_{C^\flat}/t\simeq\mathcal O_C/p$, so $\beta\bmod t$ is the identity on $B\otimes_{\F_p}(\mathcal O_C/p)$. Both $S^+$ and $R^{\flat+}$ are $t$-torsion-free and $t$-adically complete, so induction modulo $t^n$ and passage to the inverse limit show that $\beta$ is an isomorphism. Hence
\[
 R^\flat\simeq\bigl(B\widehat\otimes_{\F_p}\mathcal O_{C^\flat}\bigr)[1/t]
\]
functorially in the formal chart and equivariantly for the $G_{\Q_p}$-action on the coefficient fields.

\smallskip\noindent\emph{Step 4: Local tilde-limits and global gluing.}
Let $A_C^+$ be the integral closure of $A_C$ in $A_C[1/p]$. Any continuous valuation bounded by $1$ on $A_C$ is also bounded by $1$ on $A_C^+$; because $R^+$ is integrally closed in $R$ (Step~2), the image of $A_C^+$ lands in $R^+$, and the image of $A_C$ is already dense in $R^+$, so replacing the ring of definition by $A_C^+$ leaves $(R,R^+)$ unchanged.

Let $L_0=\operatorname*{colim}_\phi A_C^+$ and $L=L_0[1/p]$, equipped with the $p$-adic topology defined by $L_0$. A compatible family of continuous valuations on the finite-level affinoids defines a valuation on $L$ bounded by $1$ on $L_0$ whose value group is generated by values at finite stages; continuity at each finite stage yields a power of $|p|$ below any given value, so the valuation is continuous on $(L,L_0)$. In particular it kills $\bigcap_n p^n L_0$, so passage to the separated completion $(R,R^+)$ loses no point. By \citet[Proposition~3.9 and Lemma~3.10, pp.~470--471]{Huber1993} (quoted in \citealp[Proposition~2.11]{Scholze2012}), the completion map $\Spa(R,R^+)\to\Spa(L,L_0)$ is a homeomorphism identifying rational subsets, and every rational subset $U(f_1,\ldots,f_m/g)\subset\Spa(R,R^+)$ is invariant under sufficiently small perturbations of its defining elements. Approximating $f_1,\ldots,f_m,g$ by elements of the dense subring $L$, every rational subset of $\Spa(R,R^+)$ can be defined by elements of $L$ together with a finite unit-ideal witness $\sum h_j f_j=1$ in $L$. Because all finitely many defining elements and witness coefficients occur at a single finite stage, every rational subset descends to and pulls back from a finite stage. Thus $|\Spa(R,R^+)|\to\varprojlim_\phi|\Spa(A_C[1/p],A_C^+)|$ is a homeomorphism, and density of $L$ in $R$ gives density in residue fields on rational neighborhoods. Hence $\Spa(R,R^+)$ is a tilde-limit of the local affinoid tower in the sense of \citet[Definition~7.14]{Scholze2012}.

For gluing, consider a principal formal open $D(\bar f)\subset\Spf(A)$. Since $\phi(f)$ is a unit modulo $p$ on $D(\bar f)$, $\widehat{A[1/f]}_p$ is $\phi$-stable, and its completed tower is canonically $\widehat{D[1/f]}_p$ (both sides are $p$-torsion-free, $p$-adically complete, and equal to $B[1/\bar f]$ modulo $p$). After scalar extension this open is the rational domain $|f|=1$. Writing $b\in B$ for the image of $\bar f$, we have $f-b^\sharp\in pR^+$; since $|f|,|b^\sharp|\le 1$, $|f|=1$ is equivalent to $|b^\sharp|=1$, which corresponds under tilting to $|b|=1$. Functoriality supplies the cocycle identities on overlaps, so the local perfectoid spaces glue to a perfectoid space $Y$ \citep[Theorem~6.3 and Proposition~6.17]{Scholze2012}.

To see that the formal generic-fibre charts cover all of $(X_C)^{\mathrm{ad}}$ (over the non-Noetherian rank-$1$ valuation ring $\mathcal O_C$), let $x\in(X_C)^{\mathrm{ad}}$. The structure morphism $(X_C)^{\mathrm{ad}}\to\Spa(C,\mathcal O_C)$ equips the residue field $k(x)$ with a valuation ring $k(x)^+$ containing $\mathcal O_C$ in which $p$ lies in the maximal ideal, so $\Spec k(x)^+\to\Spec\mathcal O_C$ sends the closed point to the closed point. By the valuative criterion of properness for $X_{\mathcal O_C}\to\Spec\mathcal O_C$, the morphism $\Spec k(x)\to X_C$ extends uniquely to $\Spec k(x)^+\to X_{\mathcal O_C}$, sending the closed point into one of the open affine charts of our chosen cover. Thus $x$ lies in the corresponding formal generic-fibre chart. It follows globally that
\begin{equation}
 Y\sim\varprojlim_\phi(X_C)^{\mathrm{ad}},\qquad
 Y^\flat\sim\varprojlim_{F_{X_0}\times\mathrm{id}}(X_0\times_{\F_p}C^\flat)^{\mathrm{ad}}.
 \label{eq-tower-tilde}
\end{equation}

\smallskip\noindent\emph{Step 5: Finite coefficients, endomorphism action, and Galois equivariance.}
Set $\Lambda_r=\Z/\ell^r$. Algebraic-to-adic comparison \citep[Theorem~9.7]{Scholze2012}, proper base change \citep[Expos\'e~XII, Theorem~5.1]{SGA4}, and cohomology continuity for tilde-limits \citep[Corollary~7.18]{Scholze2012} give
\[
 \operatorname*{colim}_T H^i(X_{\bar\eta},\Lambda_r)
 \simeq H^i(Y,\Lambda_r)
 \simeq H^i(Y^\flat,\Lambda_r)
 \simeq \operatorname*{colim}_{F^*} H^i(X_0\times_{\F_p}C^\flat,\Lambda_r),
\]
where the middle isomorphism is the tilting equivalence of \'etale sites \citep[Theorem~7.12]{Scholze2012} and the last applies continuity to the second relation in \eqref{eq-tower-tilde}. Since $F_{X_0}\times\mathrm{id}$ is a universal homeomorphism, it induces an equivalence of \'etale sites \citep[Tag~04DY]{Stacks2026}, so the stage-$0$ map into the colimit is an isomorphism. Because $C^\flat$ is algebraically closed and contains the canonical copy of $\overline\F_p$ formed by its finite subfields, proper base change identifies $H^i(X_0\times_{\F_p}C^\flat,\Lambda_r)$ with $H^i(X_{\bar s},\Lambda_r)$. This proves \eqref{eq-lam-tower-finite}, compatibly with all coefficient transition maps.

On $B=\operatorname*{colim}_F(A/p)$, the induced tower automorphism is $F_B$, which under \eqref{eq-tower-tilt-map} acts on $S^+$ as $F_B\otimes\mathrm{id}$, fixing $C^\flat$; it is therefore relative Frobenius $F_{X_0}\times\mathrm{id}$. Because absolute Frobenius on $X_{\bar s}$ is the product of relative Frobenius and base Frobenius and acts trivially on the \'etale topos, relative Frobenius acts on cohomology as the inverse of arithmetic Frobenius, namely geometric Frobenius. Meanwhile $G_{\Q_p}$ acts on $C$ and $C^\flat$ while fixing the $\Z_p$-tower and $B$, and acts on the canonical $\overline\F_p\subset C^\flat$ through $G_{\F_p}$. Since \eqref{eq-tower-tilt-map} and all comparison functors are canonical, \eqref{eq-lam-tower-finite} is $G_{\Q_p}$-equivariant with the special-fibre action inflated from $G_{\F_p}$.

\smallskip\noindent\emph{Step 6: Common integral characteristic polynomial and unit eigenvalues.}
Fix a degree $j$. Descend the finite data $(X_{\Q_p},\phi_{\Q_p})$ to a finitely generated subfield $K\subset\Q_p$ over $\Q$ (enlarging $K$ if necessary so that properness descends), and choose an embedding $K\hookrightarrow\C$. Write $(Z,\psi)$ for the resulting proper complex scheme and endomorphism. By semialgebraic triangulation of affine complex algebraic sets \citep[Theorems~3--4, p.~464]{Lojasiewicz1964} and the Mayer--Vietoris spectral sequence of a finite affine cover (whose finite intersections are affine by separatedness), the Betti groups $L^j=H^j(Z(\C),\Z)$ are finitely generated, even when $Z$ is singular or nonreduced. On $L^j$ modulo torsion, set
\[
 P_j(t)=\det(t-\psi^*)\in\Z[t],
\]
and factor $P_j(t)=t^{a_j}Q_j(t)$ with $Q_j\in\Z[t]$ and $Q_j(0)\ne0$. Complex comparison \citep[Expos\'e~XVI, Theorem~4.1]{SGA4} and base change between algebraically closed fields show that $P_j(t)$ is the characteristic polynomial of $T$ on $H^j(X_{\bar\eta},\Q_\lambda)$ for every prime $\lambda$.

Choose one auxiliary prime $q\ne p$ dividing neither $Q_j(0)$ nor the orders of the torsion subgroups of $L^j$ and $L^{j+1}$. Universal coefficients and complex comparison yield $H^j(X_{\bar\eta},\Z/q^r)\simeq L^j\otimes\Z/q^r$. Because $t^{a_j}$ and $Q_j(t)$ are comaximal in $\Z_q[t]$, $L^j\otimes\Z_q$ splits as a $T$-nilpotent summand plus a summand $U$ on which $T$ is invertible with characteristic polynomial $Q_j$. Thus $\operatorname*{colim}_T H^j(X_{\bar\eta},\Z/q^r)=U/q^r$. Applying \eqref{eq-lam-tower-finite} at $q$ and passing to $\varprojlim_r$ gives $H^j(X_{\bar s},\Z_q)\simeq U$, with geometric Frobenius corresponding to $T$. Consequently every root $\alpha$ of $Q_j$ is a geometric Frobenius eigenvalue on $H^j(X_{\bar s},\Q_q)$.

By \citet[Corollary~3.3.4, p.~206]{Deligne1980}, every geometric Frobenius eigenvalue on the cohomology of a finite-type $\F_p$-scheme is an algebraic number all of whose complex conjugates have modulus $p^{w/2}$ for some integer $w$. Since $Q_j$ is monic integral, $\alpha$ is an algebraic integer of degree $d=[\Q(\alpha):\Q]$, so
\[
 |N_{\Q(\alpha)/\Q}(\alpha)|=p^{wd/2}
\]
is a positive integer. This forces $wd/2$ to be a nonnegative integer, so the norm is $\pm p^m$ with $m\ge0$. Since every nonarchimedean valuation of an algebraic integer is nonnegative, $\alpha$ is a unit at every place not dividing $p$. Therefore $Q_j(0)=\pm p^{N_j}$ for some integer $N_j\ge0$, and $Q_j(0)\in\Z_\ell^\times$ for every $\ell\ne p$.

\smallskip\noindent\emph{Step 7: Integral Fitting decomposition and inverse limit.}
Let $M$ be any finitely generated $\Z_\ell$-module with an endomorphism $T$ whose characteristic polynomial on $M\otimes\Q_\ell$ is $t^a Q(t)$ with $Q(0)\in\Z_\ell^\times$. On the finite torsion subgroup $A\subset M$, some $u\ge0$ and $v\ge1$ satisfy $T^u(T^v-1)A=0$. By Cayley--Hamilton, $T^a Q(T)M\subseteq A$, so $T^{a+u}Q(T)(T^v-1)M=0$. Put $N=a+u$ and $R(t)=Q(t)(t^v-1)$. Since $R(0)\in\Z_\ell^\times$, $t^N$ and $R(t)$ are comaximal in $\Z_\ell[t]$, so B\'ezout yields
\[
 M=M_{\mathrm{nil}}\oplus M_{\mathrm{inv}},\qquad
 M_{\mathrm{nil}}=\ker T^N=\bigcup_n\ker T^n,\qquad
 M_{\mathrm{inv}}=\ker R(T)=\bigcap_n T^n M.
\]
Writing $R(t)=R(0)+tS(t)$ shows that $-R(0)^{-1}S(T)$ inverts $T$ on $M_{\mathrm{inv}}$, while $T^N=0$ on $M_{\mathrm{nil}}$. Both summands are intrinsic and preserved by every commuting group action, and $\operatorname*{colim}_T M=M_{\mathrm{inv}}$ is a finitely generated complete $\Z_\ell$-module.

Apply this decomposition in every degree to $M^j=H^j(X_{\bar\eta},\Z_\ell)$ (valid by Step~6). Taking the exact filtered colimit $\operatorname*{colim}_T$ of the short exact coefficient sequence
\[
 0\longrightarrow M^i/\ell^r\longrightarrow H^i(X_{\bar\eta},\Z/\ell^r)\longrightarrow M^{i+1}[\ell^r]\longrightarrow 0
\]
yields, with $E_r^i=\operatorname*{colim}_T H^i(X_{\bar\eta},\Z/\ell^r)$,
\[
 0\longrightarrow M^i_{\mathrm{inv}}/\ell^r\longrightarrow E_r^i\longrightarrow M^{i+1}_{\mathrm{inv}}[\ell^r]\longrightarrow 0.
\]
Under coefficient reduction $\Z/\ell^{r+1}\to\Z/\ell^r$, the transition map on $M^{i+1}_{\mathrm{inv}}[\ell^{r+1}]\to M^{i+1}_{\mathrm{inv}}[\ell^r]$ is multiplication by $\ell$. Because the torsion subgroup of the finitely generated $\Z_\ell$-module $M^{i+1}_{\mathrm{inv}}$ has bounded exponent, $\varprojlim_r M^{i+1}_{\mathrm{inv}}[\ell^r]=0$. Since the left-hand system has surjective transitions and inverse limit $M^i_{\mathrm{inv}}$, we obtain $\varprojlim_r E_r^i=M^i_{\mathrm{inv}}$. On the special fibre, finiteness of $H^i(X_{\bar s},\Z/\ell^r)$ gives Mittag--Leffler and $\varprojlim_r H^i(X_{\bar s},\Z/\ell^r)=H^i(X_{\bar s},\Z_\ell)$. Combining this with \eqref{eq-lam-tower-finite} proves \eqref{eq-lam-tower-integral} equivariantly, and tensoring with $\Q_\ell$ (which commutes with filtered colimits) gives \eqref{eq-lam-tower-rational}.
\end{proof}

\begin{proposition}[Limits of the Frobenius comparison]
\label{prop-lam-tower-hypotheses}
Under the hypotheses of Theorem~\ref{thm-lam-tower}, $\phi_\eta$ need not be surjective, the comparison need not recover all generic inertia invariants, and the pre-completion ring direct limit $M=\operatorname*{colim}_\phi A$ need not be $p$-adically separated. If flatness of $X$ is omitted, even the finite-coefficient comparison \eqref{eq-lam-tower-finite} can fail.
\end{proposition}

\begin{proof}
For the first two assertions, take $X=\Spec\Z_p[x]/(x(x-p))$ with $\phi^\#(x)=0$. Then $X$ is finite flat of rank $2$ and $\phi$ reduces to Frobenius on $\F_p[x]/(x^2)$. On generic $H^0\simeq\Z_\ell^2$ (with trivial Galois action), $T(a,b)=(a,a)$, so $\operatorname*{colim}_T H^0$ and special $H^0$ have rank $1$, strictly smaller than generic inertia invariants of rank $2$. For nonseparatedness, take $X=\Spec\Z_p[\epsilon]/(\epsilon^2)$ with $\phi^\#(\epsilon)=p\epsilon$: the pre-completion direct limit is $\Z_p\oplus\Q_p\epsilon$, whose $p$-adic completion is $\Z_p$. Finally, $X=\Spec\F_p$ over $\Z_p$ with $\phi=\mathrm{id}$ is proper of finite presentation with Frobenius reduction, empty generic fibre, and nonzero special $H^0$.
\end{proof}

\section{Bad-prime splitting and qualifications for proper \texorpdfstring{$\Lambda$}{Lambda}-schemes}
\label{sec-bad-fibres}

Combining Theorem~\ref{thm-lam-tower} with Theorem~\ref{thm-lam-generic} determines the cohomology and local zeta factor of every special fibre of a proper flat $\Lambda$-scheme over $\Z$.

\begin{theorem}[Bad-prime splitting for proper flat $\Lambda$-schemes]
\label{thm-lam-bad-splitting}
Let $X$ be a proper flat $\Lambda$-scheme of finite type over $\Z$. For every prime $p$ and every $\ell\ne p$,
\begin{equation}
 H^i(X_{\overline\F_p},\Q_\ell)\simeq\bigoplus_j V_{p,i,j}\otimes\Q_\ell(-j),
 \label{eq-bad-splitting}
\end{equation}
where each $V_{p,i,j}$ is a semisimple $G_{\F_p}$-representation with finite image. In particular, geometric Frobenius is semisimple with eigenvalues $\xi p^j$ ($\xi$ a root of unity, $j\in\Z$), and after a finite extension of $\F_p$ every cohomology group is a direct sum of integral Tate twists. Consequently every local factor $Z(X_{\F_p},p^{-s})$ and every factor of $R_{X,S}(s)$ in Theorem~\ref{thm-lam-euler-correction} is cyclotomic integral-Tate, including at bad primes.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm-lam-tower} to $X_{\Z_p}$ with $\phi=\psi_p$. Since $X$ is proper (hence separated), \citet[Theorem~6.1 and Corollary~6.2]{Borger2009} show that $H^i(X_{\overline\Q},\Q_\ell)$ has abelian $G_\Q$-action and splits over a finite-index subgroup $G_{\Q(\zeta_N)}$ into integral Tate twists $\Q_\ell(-j)$. Averaging an equivariant projection over the finite quotient shows that $H^i(X_{\overline\Q},\Q_\ell)$ is semisimple over $\Q_\ell$, with irreducible constituents becoming characters $\epsilon\epsilon_\ell^{-j}$ ($\epsilon$ of finite order) over $\overline\Q_\ell$. The $G_{\Q_p}$-stable direct summand $H^i(X_{\overline\F_p},\Q_\ell)$ supplied by Theorem~\ref{thm-lam-tower} is therefore semisimple of the same form, with trivial inertia action since it is inflated from $G_{\F_p}$. Grouping the finite-order unramified characters over $\Q_\ell$ gives \eqref{eq-bad-splitting} and eigenvalues $\xi p^j$.

Finally, by the Grothendieck--Lefschetz trace formula \citep[Expos\'e~XV, Section~3, no.~2, equation~(1)]{SGA5},
\[
 Z(X_{\F_p},t)=\prod_i\det\bigl(1-tF_p\mid H^i(X_{\overline\F_p},\Q_\ell)\bigr)^{(-1)^{i+1}}.
\]
Every determinant splits into cyclotomic integral-Tate factors by \eqref{eq-bad-splitting}, and the canonical generic local factors in Theorem~\ref{thm-lam-euler-correction} have the same form; taking their ratio yields the final claim.
\end{proof}

\begin{remark}[Derived splitting over $\Spec\F_p$]
For \emph{every} separated finite-type $\F_p$-scheme $Y$ (with no $\Lambda$-structure required), $R\Gamma_c(Y_{\overline\F_p},\Q_\ell)$ splits noncanonically as $\bigoplus_i H_c^i(Y_{\overline\F_p},\Q_\ell)[-i]$ in $D^b_c(\Spec\F_p,\Q_\ell)$: because $G_{\F_p}\simeq\widehat\Z$ has cohomological dimension $1$ \citep[Chapter~I, Section~3.4, and Chapter~II, Sections~3.1--3.3]{SerreGaloisCohomology}, continuous \'etale $\Ext^r$ vanishes for all $r\ge2$ \citep[Section~2]{Jannsen1988} (cf.\ \citealp[Sections~1.1.2--1.1.3]{Deligne1980}), splitting every canonical truncation triangle.
\end{remark}

\begin{proposition}[Proper splitting does not preserve multiplicities]
\label{prop-lam-multiplicity-loss}
Even for a finite flat proper $\Lambda$-scheme, the bad special-fibre cohomology need not equal the generic-fibre cohomology or its inertia invariants; Theorem~\ref{thm-lam-bad-splitting} therefore does not remove the finite correction in Theorem~\ref{thm-lam-euler-correction}.
\end{proposition}

\begin{proof}
Take $X=\mu_p=\Spec\Z[t]/(t^p-1)$ with $\psi_q(t)=t^q$. Then $X$ is finite flat of rank $p$ with commuting Frobenius lifts. Its generic geometric fibre has $p$ points ($\dim H^0=p$), whereas its reduced special fibre at $p$ is a single $\F_p$-point ($\dim H^0=1$, local factor $(1-t)^{-1}$). On the other hand, $X_\Q=\Spec\Q\sqcup\Spec\Q(\zeta_p)$ has one residue-degree-$1$ prime above $p$ on each component, giving generic canonical local factor $(1-t)^{-2}$ (inertia invariants of dimension $2$). The finite correction of Theorem~\ref{thm-lam-euler-correction} at $p$ is therefore $1-t$.
\end{proof}

\begin{corollary}[The vertical elliptic blowup has no Frobenius lift]
\label{cor-lam-blowup}
Let $E\subset\PP^2_{\F_p}$ be a smooth plane cubic and set $\mathcal B=\Bl_E(\PP^2_{\Z_p})$. Although $\mathcal B$ is a proper flat $\Z_p$-scheme with generic fibre $\PP^2_{\Q_p}$, it admits no $\Z_p$-endomorphism lifting absolute Frobenius on its special fibre. More generally, no proper flat $\Z_p$-scheme $\mathcal X$ with $H^i(\mathcal X_{\overline\Q_p},\Q_\ell)=0$ and $H^i(\mathcal X_{\overline\F_p},\Q_\ell)\ne0$ admits such a Frobenius lift.
\end{corollary}

\begin{proof}
The general obstruction is immediate from the direct-summand conclusion of Theorem~\ref{thm-lam-tower}. For $\mathcal B$, the centre $E$ is locally cut out by the regular sequence $(p,F)$ (with $F\bmod p$ defining $E$), so the blowup charts $F=pu$ and $p=Fv$ show that $\mathcal B$ is integral (hence $\Z_p$-flat) and projective with generic fibre $\PP^2_{\Q_p}$. Its special fibre is the reduced union $D\cup_E P$ of the strict transform $D\simeq\PP^2_{\F_p}$ and the exceptional divisor $P=\PP(N_{E/\PP^2_{\Z_p}})$, a $\PP^1$-bundle over $E$ meeting $D$ along a section $E\hookrightarrow P$. The exact sequence of constant $\Q_\ell$-sheaves on $D\cup_E P$ gives
\[
 H^2(D)\oplus H^2(P)\longrightarrow H^2(E)
 \longrightarrow H^3(\mathcal B_{\overline\F_p})
 \longrightarrow H^3(D)\oplus H^3(P)\longrightarrow H^3(E).
\]
The first map is surjective because $E\hookrightarrow P$ is a section, and $H^3(D)=H^3(E)=0$. By proper and smooth base change \citep[Expos\'e~XII, Theorem~5.1 and Corollary~5.2; Expos\'e~XVI, Theorem~2.1]{SGA4}, the relative cohomology of $P\to E$ is $\Q_\ell$ in degree $0$, $\Q_\ell(-1)$ in degree $2$, and $0$ otherwise. In the Leray spectral sequence for $P\to E$, the sole term of total degree $3$ is $H^1(E,\Q_\ell)(-1)$, and all differentials entering or leaving it vanish since $\operatorname{cd}(E)=2$. Thus $H^3(\mathcal B_{\overline\F_p},\Q_\ell)\simeq H^1(E_{\overline\F_p},\Q_\ell)(-1)$ has dimension $2$, whereas $H^3(\PP^2_{\overline\Q_p},\Q_\ell)=0$.
\end{proof}

\begin{corollary}[Zeros and poles of $\zeta_X$ for proper flat $\Lambda$-schemes]
\label{cor-lam-divisor}
Let $X$ be a proper flat $\Lambda$-scheme of finite type over $\Z$. Then $\zeta_X(s)$ has meromorphic continuation to $\C$, and every non-real zero or pole lies on a vertical line $\Re s\in\tfrac12\Z$: its global Dirichlet--Tate factors have non-real divisors on $\Re s=j+\tfrac12$ ($j\in\Z$), while its actual local factors and finite correction factors in Theorem~\ref{thm-lam-euler-correction} have their divisors on $\Re s=j$ ($j\in\Z$).
\end{corollary}

\begin{proof}
Theorem~\ref{thm-lam-generic} expresses the generic cohomology as an abelian Artin--Tate representation, so outside a finite prime set $S$ the zeta function agrees with a finite product of integral shifts of primitive Dirichlet $L$-functions. Restoring the primes of $S$ gives Theorem~\ref{thm-lam-euler-correction}, and Theorem~\ref{thm-lam-bad-splitting} forces every actual local factor and every factor of $R_{X,S}(s)$ to be a product of $(1-\xi p^{j-s})^{\pm1}$, whose divisors lie on $\Re s=j$. By Alp\"oge's theorem for Dirichlet $L$-functions \citep{AlpogeGRH2026} and the classical functional equations, the non-real divisors of the global shifted Dirichlet $L$-functions lie on $\Re s=j+\tfrac12$. Cancellation in a finite meromorphic product cannot introduce new divisor support.
\end{proof}

\begin{proposition}[Cyclotomic local factors do not imply a $\Lambda$-structure]
\label{prop-lam-cyclotomic-converse}
The scheme $\Spec\Z[\zeta_5]$ has cyclotomic integral-Tate local zeta factors at every prime, yet admits no Frobenius lift at $5$ and hence no $\Lambda$-structure.
\end{proposition}

\begin{proof}
Every nonzero ideal of the ring of integers $\mathcal O_K$ of a number field meets $\Z$ nontrivially (via the constant term of a minimal polynomial), so any unital $\Z$-algebra endomorphism of $\mathcal O_K$ is injective, extends to an automorphism of $K$, and hence restricts to an automorphism of $\mathcal O_K$ and of $\mathcal O_K/p\mathcal O_K$. For $K=\Q(\zeta_5)$, $\Phi_5(T)\equiv (T-1)^4\pmod 5$, so $\Z[\zeta_5]/(5)\simeq\F_5[\varepsilon]/(\varepsilon^4)$, whose Frobenius kills $\varepsilon\ne0$ and is therefore not an automorphism. By contrast, every local zeta factor of $\Spec\mathcal O_K$ is a product of $(1-t^f)^{-1}=\prod_{\xi^f=1}(1-\xi t)^{-1}$, which is cyclotomic integral-Tate of weight $0$.
\end{proof}

\begin{remark}[The remaining separated nonproper case]
Theorem~\ref{thm-lam-doubling} is nonseparated, while Theorem~\ref{thm-lam-tower} uses properness. Curves of arbitrary (even nonseparated) type are settled in the companion paper \citep{ConnesVIILifts}, and nonproper toric and constructible models are treated in Sections~\ref{sec-toric}--\ref{sec-finite-powers} below. It remains open whether every separated, nonproper, flat finite-type $\Lambda$-scheme over $\Z$ has cyclotomic integral-Tate zeta factors at its bad primes.
\end{remark}

\section{Nonproper toric quotients and constructible power-stable images}
\label{sec-toric}

In higher dimension without properness, power maps acting on toric quotients and constructible images yield exact all-prime local zeta factorizations. Recall the canonical torification of a split toric scheme \citep[Section~1.3.3, Propositions~1.12 and~1.14, author version pp.~7--8]{LPtorus}: each cone $\sigma$ of the fan corresponds to a torus orbit $T_\sigma$ with cocharacter lattice $N_\sigma$, and any fan automorphism induces isomorphisms of these lattices. Write $[m]$ for the coordinatewise $m$th power map on a split torus.

\begin{theorem}[Power-stable opens and their exact zeta factors]
\label{thm-lam-toric-open}
Over $\overline\F_p$, suppose a finite fan defines a split toric scheme, a finite group $G$ acts by fan automorphisms, and a finite geometric quotient exists (its geometric fibres are the $G$-orbits). Suppose Frobenius descends to the quotient and acts upstairs as $b[p]$, where $b$ is a finite-order fan automorphism normalizing $G$. Let $V$ be a descended open in the quotient satisfying $[m](V)\subseteq V$ for some integer $m>1$ prime to $p$. Then the preimage of $V$ upstairs is a union of whole torus orbits. Letting $S$ be the set of retained cones and setting
\[
 D_{j,k}=\bigoplus_{\sigma\in S,\ \dim T_\sigma=k}\bigwedge^{k-j}(N_\sigma\otimes\Q)
 \qquad(0\le j\le k),
\]
the actual local zeta factor---including in wild characteristics $p\mid|G|$---is
\[
 Z(V,t)=\prod_{k,\ 0\le j\le k}\det\bigl(1-p^j t\,b\mid D_{j,k}^G\bigr)^{(-1)^{k-j+1}}.
\]
In particular, every reciprocal zero or pole has the form $\xi p^j$ where $\xi$ is a root of unity of order dividing the order of $b$.
\end{theorem}

\begin{proof}
The closed complement $Z$ of the preimage of $V$ upstairs satisfies $[m]^{-1}(Z)\subseteq Z$. If $Z\cap T_\sigma$ contains a geometric point $x$, it contains the entire $[m^n]$-preimage of $x$ for every $n\ge1$. In split coordinates on $T_\sigma$, this preimage is a Cartesian grid with $m^n$ distinct values in each coordinate. After clearing denominators by a monomial, any nonzero Laurent polynomial on $T_\sigma$ has coordinate degrees strictly below $m^n$ for large $n$ and therefore cannot vanish on the grid by repeated univariate interpolation. Thus $T_\sigma\subseteq Z$, so the preimage of $V$ is a union of whole orbits indexed by a $(G,b)$-stable set $S$ of cones.

Put $F=b[p]$. A $G$-orbit above a point of $V(\F_{p^n})$ is $F^n$-stable. Summing $\#\operatorname{Fix}(gF^n)$ over $g\in G$ counts each $F^n$-stable orbit exactly $|G|$ times (each point on the orbit has a coset of its stabilizer as valid elements $g$) and each unstable orbit $0$ times. A fixed point on $T_\sigma$ requires $gb^n(\sigma)=\sigma$; letting $A$ be the induced finite-order automorphism of $N_\sigma$, the fixed points on $T_\sigma$ form the kernel of the torus isogeny with matrix $p^n A-I$. Its determinant is prime to $p$, so Smith normal form gives $|\det(p^n A-I)|$ points. Because the eigenvalues of $A$ lie on the unit circle in conjugate-inverse pairs and $p^n>1$,
\[
 |\det(p^n A-I)|=\det(p^n I-A)=\sum_{j=0}^k (-1)^{k-j} p^{nj}\Tr\Bigl(A\;\Big|\;\bigwedge^{k-j}(N_\sigma\otimes\Q)\Bigr),
\]
where $k=\dim T_\sigma$. Averaging over $g\in G$ projects onto $G$-invariants over $\Q$, giving
\[
 \#V(\F_{p^n})=\sum_{k,\ 0\le j\le k}(-1)^{k-j} p^{nj}\Tr\bigl(b^n\mid D_{j,k}^G\bigr).
\]
Exponentiating $\sum_{n\ge1}\#V(\F_{p^n})t^n/n$ yields the displayed formula, with no tameness hypothesis at $p$.
\end{proof}

\begin{corollary}[Quasi-finite arithmetic models]
\label{cor-lam-toric-model}
Let $X$ be an integral flat arithmetic model with a separated quasi-finite birational morphism to a separated normal integral model $Y$. Suppose the fibre $Y_{\F_p}$ satisfies the geometric hypotheses of Theorem~\ref{thm-lam-toric-open}, with a power map $[m]$ ($m>1$, $p\nmid m$) intertwining generically with an endomorphism of $X$. Then the zeta-factor formula of Theorem~\ref{thm-lam-toric-open} holds for $X_{\F_p}$. In particular, two prime power operators of coprime exponents yield the formula at every prime where these descriptions hold.
\end{corollary}

\begin{proof}
By normality of $Y$ and birationality, the normalization of $Y$ in $X$ is $Y$, so Zariski's main theorem \citep[Tag~02LR]{Stacks2026} identifies $X$ with an open subscheme of $Y$. Because $Y$ is separated and $X_\Q$ is schematically dense in $X$ by flatness, the generic intertwining extends over the base, making $X_{\F_p}$ a power-stable open in $Y_{\F_p}$. Apply Theorem~\ref{thm-lam-toric-open}.
\end{proof}

\begin{remark}
In Theorem~\ref{thm-lam-toric-open} for $G=\mathfrak S_2$ interchanging the coordinates of $\Gm^2$ over $\F_q$, the two fixed-point counts give $\bigl((q-1)^2+(q^2-1)\bigr)/2=q(q-1)$, matching trace and nonzero norm coordinates of a monic quadratic and properly accounting for conjugate nonsplit pairs and diagonal stabilizers.
\end{remark}

We next treat constructible subsets of tori and geometrically injective images in finite toric quotients, allowing components of varying dimensions and nonseparated sources.

\begin{theorem}[Constructible power-stable images]
\label{thm-lam-constructible-torus}
Let $S$ be a constructible subset of a torus $T/\overline\F_p$ satisfying $[\ell](S)\subseteq S$ for infinitely many distinct rational primes $\ell$. Then $S$ is a closed finite union of translates of connected subtori. Moreover, in the finite toric quotient and descent setting of Theorem~\ref{thm-lam-toric-open}, if $X/\F_p$ is of finite type and admits a morphism to the quotient that is injective on geometric points with image preserved by the same infinite family of powers, then every reciprocal zero or pole of $Z(X,t)$ has the form $\xi p^j$ for a root of unity $\xi$ and $0\le j\le\dim X$.
\end{theorem}

\begin{proof}
For each irreducible component $V$ of the closure $\overline S$, pick a point $x_V\in V$ lying on no other component. Every point of $T(\overline\F_p)$ has finite order; choose an allowed prime $\ell\ne p$ not dividing the order of any $x_V$. Some positive power $m=\ell^e$ fixes every $x_V$. Continuity gives $[m](\overline S)\subseteq\overline S$, so the irreducible set $[m](V)$ contains $x_V$ and lies in $V$; since $[m]$ is finite and preserves dimension, $[m](V)=V$.

That a $[m]$-invariant irreducible closed subvariety $V\subset T$ is a translate of a connected subtorus is the torus case of \citet[Definition~2.1(d), Theorem~3.4, and Proposition~7.1]{PinkRoessler2004}. Directly: compactifying $T$ in $(\PP^1)^n$, $[m]$ pulls the product polarization back to its $m$th power, so $[m^k]|_V$ has degree $m^{k\dim V}$ on $\overline V$. Because $[m^k]$ is \'etale on $T$, $[m^k]|_V$ is generically separable, and its generic geometric fibre has cardinality $\#(T[m^k]\cap\Stab(V))$ (for a general point of $V$, any translate not stabilizing $V$ meets $V$ in a proper closed subset). Since $\Stab(V)^\circ_{\mathrm{red}}$ is a torus, $\#(T[m^k]\cap\Stab(V))\le [\Stab(V):\Stab(V)^\circ]m^{k\dim\Stab(V)}$. Letting $k\to\infty$ gives $\dim V\le\dim\Stab(V)$, while the reverse inequality is clear; thus $V$ is a translate of $\Stab(V)^\circ_{\mathrm{red}}$.

Next, $S\cap V$ contains a dense open of $V$. If $y\in V\setminus S$, then every $[m^k]|_V$-preimage of $y$ lies in the fixed proper closed subset $V\setminus(S\cap V)$. Each such fibre is a translate of the full $m^k$-torsion grid of the connected subtorus $H=\Stab(V)^\circ_{\mathrm{red}}$. For large $k$, the exponent vectors of a nonzero Laurent polynomial on $H$ remain distinct modulo $m^k$, so the corresponding characters on $H[m^k]$ are linearly independent (even in characteristic $p$ since $p\nmid m$); translating multiplies coefficients by units. Thus no proper closed subset contains all such grids, forcing $V\subseteq S$ and proving the first claim.

For the second claim, pull the constructible image of $X$ back through the finite quotient and intersect with each torus orbit. Each intersection is constructible and power-stable, hence a closed finite union of translates of connected subtori. The dimension filtration on orbits descends through $G$ and Frobenius. On each stratum, every multiple intersection of component cosets is empty or a finite union of cosets of subtori. Passing to a finite extension $\F_q$ splitting the tori, translating points, strata, and components and trivializing the fan twist, $H_c^*(T',\Q_{\ell'})$ ($\ell'\ne p$) of a split $d$-torus is a sum of Tate twists of weights $2j$ ($0\le j\le d$). For a closed union, the alternating sheaf complex of the nonempty multiple intersections resolves the constant sheaf (on stalks it is an augmented simplex), so every Frobenius eigenvalue over $\F_q$ is a power $q^j$ ($0\le j\le\dim X$). Subquotients and extensions preserve the set of eigenvalues, so over $\F_p$ every eigenvalue has the form $\xi p^j$. Taking $G$-invariants of the direct image along the finite quotient is exact over $\Q_{\ell'}$ (even when $p\mid|G|$) and recovers the constant sheaf downstairs, since higher direct images vanish by proper base change. Finally, geometric injectivity identifies $X(\F_{p^r})$ with the Frobenius-fixed points of its image for every $r$ by Galois descent of points, without requiring separatedness of $X$. Multiplying the zeta factors over the disjoint strata (and noting that a finite-type geometrically injective morphism is quasi-finite, preserving the dimension bound) finishes the proof.
\end{proof}

\begin{remark}
On a single torus stratum, one prime-to-$p$ power map commuting with Frobenius already suffices if the geometric components of $\overline S$ form a single Frobenius orbit: all components then have equal dimension, so the finite map permutes the transitive orbit and some iterate fixes every component.
\end{remark}

\begin{corollary}[Finite generators in a $\lambda$-ring]
\label{cor-lam-finite-generators}
Let $R$ be a torsion-free special $\lambda$-ring generated as a $\lambda$-ring by finitely many finite elements (elements $x$ whose $\lambda$-series $\lambda_t(x)=\sum_j\lambda^j(x)t^j$ is a polynomial), or by finitely many differences of such elements. Then $\Spec R$ is of finite type over $\Z$, and at every prime $p$ every reciprocal zero or pole of $Z((\Spec R)_{\F_p},t)$ has the form $\xi p^j$ with $\xi$ a root of unity and $0\le j\le\dim(\Spec R)_{\F_p}$.
\end{corollary}

\begin{proof}
For a finite element of degree at most $d$, the universal special $\lambda$-ring is $\Z[u_1,\ldots,u_d]^{\mathfrak S_d}$, with elementary symmetric functions mapping to $\lambda^j(x)$ and Adams operations given by coordinatewise powers \citep[Section~2, p.~1184]{Davydov1997}. Tensoring over the finitely many finite elements (occurring directly or on both sides of generating differences) gives a surjection onto $R$, embedding $\Spec R$ as a closed subscheme of a finite permutation quotient of affine space. Because the coefficients of a monic polynomial determine its multiset of roots over any algebraically closed field, this remains a geometric quotient after arbitrary base change. Applying Theorem~\ref{thm-lam-constructible-torus} at every prime $p$ proves the corollary.
\end{proof}

\begin{example}[A quadratic character and a bad correction]
\label{ex-lam-fifth-ratio}
In $\Sym^2\Gm$ with sum $u$ and product $v$, the reduced horizontal locus where the ratio of the two coordinates is a fifth root of unity is defined by
\[
 (u^2-4v)(u^4-3u^2 v+v^2)=0,\qquad v\ne0.
\]
Monicity in $u$ and generic reducedness show that this defines the flat closure. All Adams power maps preserve the saturated kernel, hence so do the exterior operations by Newton's identities and torsion-freeness; the generators $u,v,v^{-1}$ are finite of degrees $2,1,1$. Let $\chi_5$ be the nontrivial quadratic character modulo $5$. For $p\ne5$ and $Q=p^r$, the allowed values of $u^2/v$ are $4$ and the roots of $c^2-3c+1$ (both in $\F_Q$ precisely when $Q\equiv\pm1\pmod 5$), giving $(2+\chi_5(p)^r)(Q-1)$ points (at $p=2$ the value $4=0$ yields $u=0$ and $Q-1$ choices of $v\ne0$). At $p=5$ all three values coincide, leaving $Q-1$ points. The global zeta function is therefore
\[
 \zeta_X(s)=\left(\frac{\zeta(s-1)}{\zeta(s)}\right)^2
 \frac{L(s-1,\chi_5)}{L(s,\chi_5)}\cdot\frac{1-5^{1-s}}{1-5^{-s}}.
\]
\end{example}

\begin{proposition}[No fixed finite list of powers suffices uniformly]
\label{prop-lam-transient-slices}
For any nonempty finite list of distinct primes, there is a flat closed subscheme of $\Gm^3$ over $\Z$ admitting commuting Frobenius lifts for every listed prime whose local zeta factor has weight-$1$ roots at infinitely many other primes.
\end{proposition}

\begin{proof}
Let $N$ be the product of the listed primes and write $z,x,y$ for the coordinates on $\Gm^3$. Over $\overline\Q$, take the full $(x,y)$-torus at every nonprimitive $N$th root of unity $z$ and the open elliptic curve $y^2=x^3-x$ at every primitive $N$th root $z$. This union descends to $\Q$; let $X\subset\Gm^3$ be its flat reduced schematic closure over $\Z$. Every listed coordinatewise prime power maps every primitive slice into a nonprimitive slice and preserves all nonprimitive slices, supplying commuting Frobenius lifts at every prime dividing $N$. Outside finitely many primes the slices remain disjoint and smooth, and at every prime $p\equiv 1\pmod N$ all slices split over $\F_p$. Each elliptic slice contributes the weight-$1$ numerator of its smooth projective completion with the same sign, while tori and omitted points contribute only even Tate weights, so cancellation is impossible.
\end{proof}

\section{Sharp finite-power thresholds and horizontal torsion-coset models}
\label{sec-finite-powers}

Although no universal finite set of primes suffices across all models, a fixed fibre requires only finitely many prime powers determined sharply by its component count.

\begin{theorem}[Sharp finite bound from the component count]
\label{thm-lam-component-powers}
Let $S$ be a nonempty constructible subset of a torus $T/\overline\F_p$ whose Zariski closure $\overline S$ has $N$ irreducible components. If there exist $N$ distinct primes $\ell\ne p$ and integers $e_\ell\ge1$ such that $[\ell^{e_\ell}](S)\subseteq S$, then $S$ is a closed finite union of translates of connected subtori; in fact every component of $\overline S$ is periodic under at least one of the given powers.

If $T$ is split over $\F_q$ and $S$ is defined over $\F_q$, one may instead take $N$ to be the number of $\F_q$-irreducible components of $\overline S$ (Frobenius orbits of geometric components). Both bounds are sharp as functions of $N$.
\end{theorem}

\begin{proof}
Fix a geometric irreducible component $V$ of $\overline S$ and choose a point $v\in V$ on no other component. For each allowed prime $\ell$, set $b=\ell^{e_\ell}$. Choosing for each component $U$ a component $U'$ containing $[b](U)$ yields a directed path from $V$ that enters a cycle. Since $[b]$ is finite, dimension never decreases along edges and is constant on the cycle, forcing $[b](U)=U'$ on the cycle. Thus every cycle component is periodic under $[b]$, and by the degree-and-stabilizer argument of Theorem~\ref{thm-lam-constructible-torus} is a translate of a connected subtorus.

Because every point of $T(\overline\F_p)$ is torsion, write $v=v_{(\ell)}v^{(\ell)}$ as the product of its $\ell$-primary part (order $\ell^j$) and prime-to-$\ell$ part (order $n$). Choose $h$ past the tail of the path with $e_\ell h\ge j$ and $b^h\equiv 1\pmod n$ (vacuous if $n=1$). The component $C_\ell$ reached at step $h$ is periodic and contains $[b^h](v)=v^{(\ell)}$.

In the geometric count, if $C_\ell=V$ for some $\ell$, then $V$ is periodic. Otherwise, by pigeonhole among the $N-1$ remaining components, two distinct primes $\ell,\ell'$ give $C_\ell=C_{\ell'}=cH$ for a connected subtorus $H$. Writing $w=vH$ and $\bar c=cH$ in $T/H$, we have $w^{(\ell)}=w^{(\ell')}=\bar c$. The left side has trivial $\ell$-part and the middle has trivial $\ell'$-part, forcing $w=\bar c$ and hence $v\in cH\ne V$, a contradiction.

In the split $\F_q$-rational count, apply pigeonhole to the $N$ Frobenius orbits. If some $C_\ell$ is Frobenius-conjugate to $V$, periodicity transfers to $V$ because Frobenius commutes with $[b]$. Otherwise two terminals for distinct $\ell,\ell'$ are conjugate: $C_\ell=cH$ and $C_{\ell'}=c^{q^j}H$ for some $j\ge0$, with the same subtorus $H$ since Frobenius acts on the split torus by $[q]$. Then $w^{(\ell)}=\bar c$ and $w^{(\ell')}=\bar c^{q^j}$. Since $p\nmid\operatorname{ord}(v)$, raising to $q^j$ preserves primary orders; comparing $\ell$-primary parts forces the $\ell$-part of $w$ to be trivial, so $w=w^{(\ell)}=\bar c$, again contradicting $v\notin C_\ell$.

Thus every component $V$ is periodic under some $[\ell^{e_\ell}]$, and the inverse torsion-grid argument of Theorem~\ref{thm-lam-constructible-torus} rules out holes in $S\cap V$.

For sharpness, take $k\ge1$ distinct primes $\ell_1,\ldots,\ell_k$, a prime $p\nmid 2\prod_i\ell_i$, and $\F_q$ containing primitive $\ell_i$th roots $\zeta_i$. In $\Gm^{k+2}$ with coordinates $z_1,\ldots,z_k,x,y$, take the union of the $k$ subtori $H_i=\{z_i=1\}$ and the elliptic open $V=\{z_i=\zeta_i\ (1\le i\le k),\ y^2=x^3-x\}$. This has $k+1$ components in both counts (all defined over $\F_q$); each $[\ell_i^{e_i}]$ preserves every $H_j$ and maps $V$ into $H_i$, yet $V$ is not a torus translate and contributes weight-$1$ Frobenius eigenvalues. For $N=1$, the elliptic open alone requires at least one power.
\end{proof}

\begin{corollary}[Sharp bound over a nonsplitting residue field]
\label{cor-lam-nonsplit-component-powers}
Let $T/\F_q$ be a torus of splitting degree $h$ (the least $h\ge1$ with $T_{\F_{q^h}}$ split), and let $S\subset T$ be a nonempty constructible $\F_q$-subset whose closure has $r$ irreducible components over $\F_q$. If $S$ is forward-invariant under powers $[\ell^{e_\ell}]$ for $1+h(r-1)$ distinct primes $\ell\ne p$, then $S_{\overline\F_p}$ is a closed finite union of translates of connected subtori. For every $h,r\ge1$, this bound is sharp as a function of $(h,r)$.
\end{corollary}

\begin{proof}
Let $F$ be geometric $q$-power Frobenius with its descent action on $T$. The geometric components fall into $r$ cycles under $F$. In the notation of Theorem~\ref{thm-lam-component-powers}, if some terminal $C_\ell$ lies in the $F$-orbit of $V$, then $V$ is periodic. Otherwise the terminals lie in the other $r-1$ cycles; each $F$-cycle decomposes into at most $h$ orbits under $F^h$ (which acts on split coordinates as $[q^h]$). With $1+h(r-1)$ primes, two terminals lie in the same $F^h$-orbit, hence share the same direction $H$ and are linked by a power of $F^h$; the split-torus argument on $T/H$ then puts $v$ in a component other than $V$, a contradiction. (More generally, two terminals in the same $F$-cycle already yield a contradiction whenever their directions agree, since $F$ induces a primary-order-preserving automorphism of $(T/H)(\overline\F_p)$.)

For sharpness with $r\ge2$, set $k=h(r-1)$, pick $k$ distinct primes $\ell_1,\ldots,\ell_k$ and a finite field $\F_q$ of characteristic not dividing $2\prod_i\ell_i$ containing primitive $\ell_i$th roots $\zeta_i$. Take $T=(\Res_{\F_{q^h}/\F_q}\Gm)^{r-1}\times\Gm^2$ (splitting degree $h$). Form the $k$ geometric hypersurfaces $H_i=\{z_i=1\}$ (forming $r-1$ rational components) together with the $F$-orbit of the elliptic open $y^2=x^3-x$ at the tuple $(\zeta_1,\ldots,\zeta_k)$ (which has length $h$ since the $\zeta_i\in\F_q$ have distinct prime orders and $F$ cyclically permutes coordinates within each block, forming one rational component). The union has $r$ components over $\F_q$, is preserved by all $k$ powers $[\ell_i]$, and fails the coset conclusion (carrying weight-$1$ eigenvalues). For $r=1$, embed the elliptic open at the identity of the nonsplit factor; zero powers do not suffice.
\end{proof}

\begin{corollary}[An effective bound from integral equations]
\label{cor-lam-equation-primes}
Let $X\hookrightarrow\A^n_\Z$ be a closed subscheme defined by integral polynomials $f_1,\ldots,f_s$ (omitting zero polynomials), and set $D=\prod_i\max(1,\deg f_i)$. If at least $D+1$ distinct rational primes $\ell$ admit positive powers $[\ell^{e_\ell}]$ acting coordinatewise on $\A^n_\Z$ and preserving $X$, then at every prime $p$, every reciprocal zero or pole of $Z(X_{\F_p},t)$ has the form $\xi p^j$ with $\xi$ a root of unity and $0\le j\le\dim X_{\F_p}$. The same holds for a constructible, geometrically injective image in a finite permutation quotient if the closures of its lifted intersections with each torus orbit are set-theoretically defined by equations of degree product at most $D$. No flatness assumption is needed.
\end{corollary}

\begin{proof}
On any coordinate torus orbit, setting the vanishing coordinates to $0$ and imposing $f_1,\ldots,f_s$ one by one shows by projective B\'ezout \citep[Theorem~I.7.7, p.~53]{Hartshorne1977} (passing to projective closures and discarding components at infinity) that in every characteristic the sum of the degrees of the distinct irreducible components of the affine zero locus---hence their number---is at most $D$. Restricting to the open torus cannot increase the component count. At most one of the $D+1$ primes equals $p$, leaving at least $D$ prime-to-$p$ powers. Apply Theorem~\ref{thm-lam-component-powers} on each orbit and the cohomology-weight argument of Theorem~\ref{thm-lam-constructible-torus}.
\end{proof}

Finally, we pass to horizontal flat models over $\Z$, where generic torsion cosets determine point counts at \emph{every} prime.

\begin{theorem}[Horizontal torsion-coset models]
\label{thm-lam-horizontal-tori}
In a split torus $T/\Q$, let $S$ be a nonempty constructible $\Q$-subset whose closure has $r$ irreducible components over $\Q$. If $r$ distinct primes $\ell$ admit powers $[\ell^{e_\ell}]$ preserving $S$ forwards, then $S(\overline\Q)$ is a closed finite union of torsion translates of connected subtori. Over an algebraically closed field of characteristic zero, the same holds with the number of geometric components.

Now let $G$ permute the coordinates of $\A^n_\Z$, and let $X\subset\A^n_\Z/G$ be a flat closed subscheme such that on every nonempty coordinate torus stratum the generic preimage of $X_\Q$ satisfies the preceding hypothesis (with its own count $r$). Then the generic torsion cosets and the $G$-action determine $\#X(\F_{p^v})$ for \emph{every} prime $p$ and $v\ge1$, including ramified primes and primes dividing $|G|$. At every prime $p$, all reciprocal zeros and poles of $Z(X_{\F_p},t)$ have the form $\xi p^j$ ($\xi$ a root of unity, $0\le j\le\dim X_{\F_p}$), and outside a finite set of primes $\zeta_X(s)$ agrees with a finite product of shifted Dirichlet $L$-functions $L(s-j,\chi)$ with integer exponents. This applies in particular to every special $\lambda$-ring of Corollary~\ref{cor-lam-finite-generators}.
\end{theorem}

\begin{proof}
For the generic assertion, fix a geometric component $V$ of $\overline S$ and choose a witness $v\in V(\overline\Q)$ on no other component. For each allowed prime $\ell$, follow $V$ under $b=\ell^{e_\ell}$ as in Theorem~\ref{thm-lam-component-powers}: the directed path enters a cycle of periodic components, each of which is a translate $cH_\ell$ of a common connected subtorus $H_\ell$ by the characteristic-zero degree-and-stabilizer argument, with $c$ torsion in $T/H_\ell$ since $c^m=c$ for some $m>1$. Because a power of $v$ lands in this cycle, the image $w_\ell\in(T/H_\ell)(\overline\Q)$ of $v$ is torsion; hence a sufficiently late iterate $[b^h]$ kills the $\ell$-part of $w_\ell$ and fixes its prime-to-$\ell$ part $w_\ell^{(\ell)}$, landing in a periodic component $C_\ell$ with coset class $w_\ell^{(\ell)}$. Because every connected subtorus of a split torus over $\Q$ is defined over $\Q$ (by its character lattice), any two terminals $C_\ell,C_{\ell'}$ in the same $G_\Q$-orbit share the same direction $H=H_\ell=H_{\ell'}$ (defined over $\Q$), so $w=w_\ell=w_{\ell'}\in(T/H)(\overline\Q)$ has $G_\Q$-conjugate classes $w^{(\ell)}$ and $w^{(\ell')}$. Since $G_\Q$ preserves primary orders of torsion points, the $\ell$-primary part of $w$ is trivial, giving $w=w^{(\ell)}$ and $v\in C_\ell$, a contradiction unless $C_\ell$ is $G_\Q$-conjugate to $V$. Pigeonhole over the $r$ rational Galois orbits (or geometric components over an algebraically closed field) therefore forces $V$ to be periodic under some $[\ell^{e_\ell}]$. The torsion-grid argument of Theorem~\ref{thm-lam-constructible-torus} fills all constructible holes in $S\cap V$, and divisibility of $H(\overline\Q)$ lifts every torsion class in $T/H$ to a torsion point of $T(\overline\Q)$.

For the integral model $X\subset\A^n_\Z/G$, choose a cyclotomic integer ring $R$ containing coordinates of torsion representatives for every generic coset on every stratum. On a stratum with nonzero coordinate set $J$, a coset is parametrized by $z_i=c_i t^{a_i}$ ($i\in J$) with $c_i\in R^\times$ and $a_i$ in the character lattice of its subtorus, and $z_i=0$ for $i\notin J$. Its affine closure over $R$ has coordinate ring the monoid algebra $R[M]$, where $M=\sum_{i\in J}\N a_i$: substitution maps the polynomial ring onto $R[M]$ since each $c_i\in R^\times$, and the monomials form a free $R$-basis. Hence this closure is flat over $R$ and has the same presentation at every prime. For each face $F$ of $M$, the locus where precisely $\{z_i:a_i\in F\}$ are nonzero is the torus coset with character lattice $\Z F$ (nonvanishing monomials form a face, and a nonzero homomorphism on $F$ extends uniquely to $\Z F$), including when $M$ is nonsaturated.

The finite projection to $\A^n_\Z/G$ of the union of these $R$-closures has closed image contained in $X$ (by flatness) and containing $X_\Q$, hence equal to $X$ by schematic density of $X_\Q$. Because the upstairs union is $G$- and Galois-stable and monomial orbit sums form a $\Z$-basis of $\Z[z_1,\ldots,z_n]^G$ (so invariants commute with reduction modulo every prime), fixing a prime of $R$ over $p$ recovers the entire geometric preimage $Y\subset\A^n(\overline\F_p)$ of $X_{\overline\F_p}$.

For $Q=p^v$, letting $F_Q$ be coordinatewise $Q$th power, counting $F_Q$-stable $G$-orbits yields
\[
 \#X(\F_Q)=\frac{1}{|G|}\sum_{g\in G}\#\{y\in Y:gF_Q(y)=y\}.
\]
Only coordinate supports preserved by $g$ contribute. Within each support, inclusion--exclusion reduces to intersections of cosets defined by monomial equations $y^a=c_a$ combined with $gF_Q(y)=y$ (exponent matrix $QP_g-I$). Either an integral row relation yields an inconsistent constant (count $0$), or Smith normal form diagonalizes the homomorphism with all nonzero invariant factors dividing $|\det(QP_g-I)|\in\Z_p^\times$, so the solution count is the lattice index (or $1$ in rank $0$). This handles repeated cosets, ramified primes where $p$-power roots of unity reduce to $1$, and wild primes $p\mid|G|$.

At every prime $p$, the closed-union resolution and $G$-invariant calculation of Theorem~\ref{thm-lam-constructible-torus} give the stated local weights $\xi p^j$. Globally, enlarge $R$ if needed to split all nonempty generic coset intersections, and invert the finitely many primes dividing their Smith invariant factors and torsion orders so that all intersection patterns specialize unchanged. On the alternating compactly supported cohomology complex of the generic union, each split torus has trivial translation action (on $H^1$ via Kummer classes, hence in all degrees by exterior powers and duality), so taking $G$-invariants produces a virtual cyclotomic Artin--Tate representation. Its trace formula gives the finite product of shifted Dirichlet $L$-functions outside the inverted primes. Finally, every ring of Corollary~\ref{cor-lam-finite-generators} is flat over $\Z$ and invariant under all prime powers on every stratum.
\end{proof}

\begin{corollary}[Unordered power graphs]
\label{cor-lam-power-graph}
For an integer $b\ge2$, let $X_b\subset\Sym^2\A^1_\Z$ be the flat closure of the unordered pairs $\{t,t^b\}$, and set $M=b^2-1$. For every prime power $Q=p^v$,
\[
 \#X_b(\F_Q)=Q+\tfrac12\bigl(\gcd(bQ-1,M)-\gcd(Q-1,M)\bigr).
\]
Denoting by $L_d(s,\chi)$ the imprimitive Dirichlet $L$-function of a character modulo $d$ (omitting all primes dividing $d$), we have the exact global identity
\[
 \zeta_{X_b}(s)=\zeta(s-1)\prod_{d\mid M}\;\prod_{\substack{\chi\bmod d\\\chi(b)=-1}} L_d(s,\chi)^{-1}.
\]
\end{corollary}

\begin{proof}
Upstairs in $\A^2$, the two graphs $(t,t^b)$ and $(t^b,t)$ meet at $t=0$ and at the geometric $M$th roots of unity, where coordinate interchange acts as $t\mapsto t^b$. Off the intersection, choosing the first graph gives a bijection with the quotient. On the intersection, replacing the count of points by the fixed-orbit count of Theorem~\ref{thm-lam-horizontal-tori} for the involution $t\mapsto t^b$ replaces $\gcd(Q-1,M)$ by $\tfrac12\bigl(\gcd(Q-1,M)+\gcd(bQ-1,M)\bigr)$ (the point $0$ contributes $0$ net correction, and both gcds automatically discard the $p$-part of $M$). This yields the displayed formula for $\#X_b(\F_Q)$.

For a fixed prime $p$, partition the geometric $M$th roots of unity by exact order $d\mid M$ with $p\nmid d$. The primitive $d$th roots form a torsor for $U_d=(\Z/d\Z)^\times$ on which Frobenius acts by multiplication by $p$ and interchange acts by multiplication by $b$. Replacing the regular representation of $U_d$ by the permutation module on $U_d/\langle b\rangle$ subtracts precisely the characters $\chi\bmod d$ with $\chi(b)=-1$, each once. Multiplying over all primes gives the exact identity with imprimitive factors $L_d(s,\chi)$.
\end{proof}

\begin{example}[The unordered graphs of cubing]
\label{ex-lam-cubing-graphs}
For $b=3$, $M=8$, and Corollary~\ref{cor-lam-power-graph} gives
\[
 \#X_3(\F_Q)=Q+\tfrac12\bigl(\gcd(3Q-1,8)-\gcd(Q-1,8)\bigr).
\]
The correction vanishes at $p=2$, and equals $-3,3,-1,1$ for $Q\equiv 1,3,5,7\pmod 8$, respectively. The characters $\chi\bmod d$ ($d\mid 8$) with $\chi(3)=-1$ are the nontrivial character modulo $4$, its lift modulo $8$, and the primitive character of discriminant $8$ (all omitted at $p=2$), yielding
\[
 \zeta_{X_3}(s)=\frac{\zeta(s-1)}{L(s,\chi_{-4})^2\,L(s,\chi_8)},
\]
where $\chi_{-4}$ and $\chi_8$ are the primitive quadratic characters of discriminants $-4$ and $8$. The intersection points colliding at $p=2$ are absorbed cleanly into the ramified Dirichlet factors.
\end{example}

\end{document}